\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\eps}{\varepsilon}
\newcommand{\rev}[1]{\widetilde{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Palindrome pairs in Arnoux--Rauzy words}
\hypersetup{pdftitle={Palindrome pairs in Arnoux-Rauzy words},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
A palindrome pair is a concatenation of two palindromes. Borchert and Rampersad proved that every Sturmian word has infinitely many lengths $n$ such that all its factors of length $n$ are palindrome pairs, and they conjectured that the Tribonacci word does not have this property. This conjecture was proved recently. We generalize it: no Arnoux--Rauzy word over at least three letters has this property. For the $k$-bonacci word with $k\ge3$, we show that all factors of length $n$ are palindrome pairs if and only if $n\in\{0,1,2,4\}$. The proofs are short and elementary, and the results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A finite word is a \emph{palindrome pair} if it is a concatenation $pq$ of two palindromes $p$ and $q$; one or both of them may be empty. Frid, Puzynina, and Zamboni~\cite{fpz} conjectured that the factors of an aperiodic infinite word cannot all be products of a bounded number of palindromes. Motivated by this conjecture, Borchert and Rampersad~\cite{br} say that an infinite word has \emph{property PP} if for infinitely many $n$ all its factors of length $n$ are palindrome pairs. They proved that every Sturmian word has property PP, and that the Thue--Morse word does not. They also stated the following conjecture, which would show that the result on Sturmian words does not carry over to episturmian words \cite[Conjecture~20]{br}: \emph{the Tribonacci word does not have property PP.}

A proof of this conjecture was made public on 19 December 2026~\cite{omr}; see the end of this section. We prove a more general statement, with a different and shorter proof. The Arnoux--Rauzy words~\cite{ar} are the usual generalization of the Sturmian words to larger alphabets, and they are special episturmian words~\cite{djp,jp,gj}. Let $A$ be an alphabet. For $a\in A$, let $\psi_a$ be the morphism with
\[
 \psi_a(a)=a,\qquad \psi_a(b)=ab\quad\text{for }b\ne a .
\]
For a sequence $d=d_1d_2d_3\cdots$ of letters, the words $\psi_{d_1}\psi_{d_2}\cdots\psi_{d_{n}}(d_{n+1})$, $n\ge0$, are prefixes of each other. If at least two letters occur infinitely often in $d$, then their lengths are not bounded, and they define an infinite word $c$. It is called the \emph{standard episturmian word} with \emph{directive sequence} $d$. If the alphabet is finite with at least two letters and every letter occurs infinitely often in $d$, then $c$ is a standard Arnoux--Rauzy word. Every Arnoux--Rauzy word has the same factors as a standard one~\cite{djp,jp}.

\begin{theorem}\label{thm:main}
Let $c$ be the standard episturmian word with directive sequence $d$. Suppose that every letter that occurs in $d$ occurs infinitely often, and that at least three letters occur in $d$. Then there are only finitely many $n$ such that all factors of $c$ of length $n$ are palindrome pairs. In particular, no Arnoux--Rauzy word over at least three letters has property PP.
\end{theorem}

For $k\ge2$, the \emph{$k$-bonacci word} is the fixed point of the morphism
\[
 0\mapsto01,\quad 1\mapsto02,\quad\dots,\quad k-2\mapsto0(k-1),\quad k-1\mapsto0
\]
that starts with $0$. For $k=2$ it is the Fibonacci word, and for $k=3$ it is the Tribonacci word.

\begin{theorem}\label{thm:bon}
Let $k\ge3$. All factors of length $n$ of the $k$-bonacci word are palindrome pairs if and only if $n\in\{0,1,2,4\}$.
\end{theorem}

\noindent\textbf{Related work.} The case $k=3$ of Theorem~\ref{thm:bon}, and so the conjecture of Borchert and Rampersad, is not new. The proof in~\cite{omr} starts with twelve explicit factors of the Tribonacci word and applies the morphism to them. It also gives more for this word: for every $n\ge14$ there is a factor of length $n$ that does not have the form $pzq$ with palindromes $p,q$ and $|z|\le2$. A Zenodo record with the title \emph{Literal palindrome pairs in Thue--Morse, Sturmian and Tribonacci words} (Z.~He, December 2026, \href{https://doi.org/10.5281/zenodo.25066848}{doi:10.5281/zenodo.25066848}) was removed by Zenodo on 18 December 2026, and we could not read it. According to a summary of its abstract by a web search engine, it contained the same case, with a proof by finite automata in the Tribonacci numeration system. We found these two sources after we had found our proof. We did not find Theorem~\ref{thm:main}, or Theorem~\ref{thm:bon} for $k\ge4$, in the literature.

Ferenczi and Zamboni~\cite{fz} showed that an Arnoux--Rauzy language on at least three letters contains only finitely many words that are clustering for the Burrows--Wheeler transform. This is a different property: a word that is perfectly clustering is a palindrome pair \cite[Section~1]{fss}, but not conversely. For example, $1001$ is a palindrome pair that is not clustering for any order of the letters, and infinitely many prefixes of $c$ are palindromes, but only finitely many of them are clustering.

\section{Palindrome pairs and the morphisms}
We write $\rev u$ for the reversal of a word $u$. Two words are \emph{conjugate} if they have the form $uv$ and $vu$. If $w=pq$ is a palindrome pair, then $\rev w=qp$ is a conjugate of $w$. Conversely, let $w=uv$ and $\rev w=vu$. Since also $\rev w=\rev v\,\rev u$, the words $u$ and $v$ are palindromes. So
\begin{equation}\label{eq:conj}
 w\text{ is a palindrome pair if and only if $w$ and $\rev w$ are conjugate,}
\end{equation}
and every conjugate of a palindrome pair is a palindrome pair \cite[Lemma~1]{br}.

For a letter $a$ and a word $u$, let
\[
 T_a(u)=\psi_a(u)\,a .
\]
By induction on the length of $u$ we get $a\,\rev{\psi_a(u)}=\psi_a(\rev u)\,a$, and therefore
\begin{equation}\label{eq:T}
 \rev{T_a(u)}=T_a(\rev u).
\end{equation}
The map $\psi_a$ is injective. So $T_a$ is injective, and $T_a(u)$ is a palindrome if and only if $u$ is a palindrome. The word $T_a(u)$ starts and ends with $a$, and of two adjacent letters in $T_a(u)$ at least one is equal to $a$.

\begin{lemma}\label{lem:desub}
If $\psi_a(u)$ is a palindrome pair, then $u$ is a palindrome pair.
\end{lemma}
\begin{proof}
We may assume that $u$ is not empty. By $a\,\rev{\psi_a(u)}=\psi_a(\rev u)\,a$, the words $\rev{\psi_a(u)}$ and $\psi_a(\rev u)$ are conjugate. So $\psi_a(u)$ and $\psi_a(\rev u)$ are conjugate by~\eqref{eq:conj}. Write $\psi_a(u)=xy$ and $\psi_a(\rev u)=yx$ with $y$ not empty. Then $y$ starts with $a$. Each $\psi_a(b)$ contains the letter $a$ only at its beginning, so the cut between $x$ and $y$ is between the images of two letters. Hence $u=x'y'$ with $\psi_a(x')=x$ and $\psi_a(y')=y$, and $\rev u=y'x'$ because $\psi_a$ is injective.
\end{proof}

\begin{lemma}\label{lem:block}
Let $z$ be a letter and let $t$ be a nonempty word that does not start with $z$, does not end with $z$, and does not contain $zz$. If $tz^M$ is a palindrome pair for some $M\ge2$, then $t$ is a palindrome.
\end{lemma}
\begin{proof}
Let $tz^M=pq$ with palindromes $p$ and $q$. If $p=tz^j$ with $j\ge0$, then $j=0$, because $p$ does not start with $z$; so $t=p$. Otherwise $q=t'z^M$, where $t'$ is a nonempty suffix of $t$. Since $q$ is a palindrome, it starts with $zz$. If $t'$ has at least two letters, then $t$ contains $zz$. If $t'$ has one letter, then $t$ ends with $z$. Both are impossible.
\end{proof}

Let $x$ be a letter. We say that a word $s$ is \emph{$x$-bad} if $s$ is not a palindrome and none of the words $sx,sx^2,sx^3,\dots$ is a palindrome pair.

\begin{lemma}\label{lem:step}
If $s$ is $x$-bad, then $T_a(s)$ is $x$-bad for every letter $a$.
\end{lemma}
\begin{proof}
By~\eqref{eq:T}, $T_a(s)$ is not a palindrome. Let $m\ge1$, and suppose that $T_a(s)x^m$ is a palindrome pair. If $a=x$, then $T_a(s)x^m=\psi_x(sx^{m+1})$, and $sx^{m+1}$ is a palindrome pair by Lemma~\ref{lem:desub}. If $a\ne x$ and $m=1$, then $T_a(s)x=\psi_a(sx)$, and $sx$ is a palindrome pair by Lemma~\ref{lem:desub}. If $a\neq x$ and $m\ge2$, then Lemma~\ref{lem:block} with $t=T_a(s)$ and $z=x$ shows that $T_a(s)$ is a palindrome. All three are contradictions.
\end{proof}

The next two lemmas give the $x$-bad words with which we start.

\begin{lemma}\label{lem:cut}
Let $a\ne b$ be letters, and let $w$ be a word that starts with $a$ and ends with $b$. Suppose that of two adjacent letters in $w$ at least one is equal to $a$. Then $w$ is $x$-bad for every letter $x\notin\{a,b\}$.
\end{lemma}
\begin{proof}
Clearly $w$ is not a palindrome. If $m\ge2$, then $wx^m$ is not a palindrome pair by Lemma~\ref{lem:block}. Suppose that $wx=pq$ with palindromes $p$ and $q$. Since $w$ is not a palindrome, and $wx$ is not a palindrome because it starts with $a\ne x$, the word $q$ has at least two letters. So $q$ ends with $bx$ and starts with $xb$. Since $x\ne b$, $q$ has at least three letters. Then $xb$ is a factor of $w$, which is impossible.
\end{proof}

\begin{lemma}\label{lem:shift}
Let $y\ne z$ be letters, and let $r$ be a nonempty word that does not start with $y$. Then $z\,T_y(r)\,y$ is $z$-bad.
\end{lemma}
\begin{proof}
The word starts with $z$ and ends with $y$, so it is not a palindrome. Let $m\ge1$, and suppose that $z\,T_y(r)\,y\,z^m$ is a palindrome pair. Then its conjugate $T_y(r)\,y\,z^{m+1}$ is a palindrome pair. We have $T_y(r)\,y=T_y(ry)$. By Lemma~\ref{lem:block} with $t=T_y(ry)$, this word is a palindrome, and so $ry$ is a palindrome by~\eqref{eq:T}. But $ry$ does not start with $y$, a contradiction.
\end{proof}

\section{Palindromic prefixes}
From now on, let $c$ and $d$ be as in Theorem~\ref{thm:main}. Let
\[
 S_i=T_{d_1}T_{d_2}\cdots T_{d_i},\qquad \pi_i=S_i(\eps)\qquad(i\ge0),
\]
where $\eps$ is the empty word. By~\eqref{eq:T}, the words $\pi_i$ are palindromes. It is known that they are exactly the prefixes of $c$ that are palindromes~\cite{djp,jp}, but we only need the following facts.

\begin{lemma}\label{lem:facts}
\begin{enumerate}
\item[\textup{(a)}] $\pi_i$ is a prefix of $\pi_{i+1}$ and of $c$, and $|\pi_i|\ge i$.
\item[\textup{(b)}] $S_i(y)$ is a factor of $c$ for every $i\ge0$ and every letter $y$ of $d$.
\item[\textup{(c)}] $y\pi_i$ is a factor of $c$ for every $i\ge0$ and every letter $y$ of $d$.
\end{enumerate}
\end{lemma}
\begin{proof}
From $T_a(uv)=\psi_a(u)T_a(v)$ we get $S_i(u)=\psi_{d_1}\cdots\psi_{d_i}(u)\,\pi_i$ for every $u$. Since $\pi_{i+1}=S_i(T_{d_{i+1}}(\eps))=S_i(d_{i+1})$, we have
\[
 \pi_{i+1}=\psi_{d_1}\cdots\psi_{d_i}(d_{i+1})\,\pi_i .
\]
So $\pi_i$ is a suffix of the palindrome $\pi_{i+1}$, and hence also a prefix, and $|\pi_{i+1}|>|\pi_i|$. Moreover, for every $m\ge0$, the prefix $\psi_{d_1}\cdots\psi_{d_m}(d_{m+1})$ of $c$ is a prefix of $\pi_{m+1}$. If $m$ is so large that this prefix is not shorter than $\pi_i$, then both are prefixes of $\pi_{\max(i,m+1)}$, and so $\pi_i$ is a prefix of $c$. This proves (a). If $u$ is a factor of $v$, then $T_a(u)$ is a factor of $T_a(v)$. For (b), choose $j\ge i$ with $d_{j+1}=y$. Then $\pi_{j+1}=S_j(y)=S_i(v)$, where $v=T_{d_{i+1}}\cdots T_{d_j}(y)$ contains the letter $y$. So $S_i(y)$ is a factor of $\pi_{j+1}$. For (c), note that $y\,T_a(u)$ is a factor of $T_a(yu)$: they are equal if $y=a$, and $T_a(yu)=a\,y\,T_a(u)$ if $y\ne a$. By induction, $y\,S_i(\eps)$ is a factor of $S_i(y)$.
\end{proof}

\begin{proposition}\label{prop:prefix}
Let $w$ be a prefix of some $\pi_N$. Then either $w=\pi_i$ for some $i$, or there are letters $a,b$ such that $w$ is $x$-bad for every letter $x\notin\{a,b\}$.
\end{proposition}
\begin{proof}
We use induction on $N$ for all directive sequences at the same time. We may assume that $w$ is not empty. Then $N\ge1$. Let $a=d_1$. Then $\pi_N=T_a(\pi')$, where $\pi'$ belongs to the sequence $d_2d_3\cdots$ and to $N-1$. The word $w$ starts with $a$. If $w$ ends with a letter $b\ne a$, then $w$ is $x$-bad for all $x\notin\{a,b\}$ by Lemma~\ref{lem:cut}. If $w$ ends with $a$, write $w=sa$. Then $s$ is a prefix of $\psi_a(\pi')$, and it is either the whole word or it is followed by $a$. Since each $\psi_a(b)$ contains the letter $a$ only at its beginning, $s=\psi_a(w')$ for a prefix $w'$ of $\pi'$, and so $w=T_a(w')$. By induction, either $w'$ is one of the palindromes that belong to $d_2d_3\cdots$, and then $w$ is some $\pi_i$, or $w'$ is $x$-bad for all letters $x$ except two, and then the same holds for $w$ by Lemma~\ref{lem:step}.
\end{proof}

\begin{proposition}\label{prop:shift}
Suppose that $d_1,\dots,d_i$ contain at least three different letters. Then $c$ has a factor of length $|\pi_i|+1$ that is not a palindrome pair.
\end{proposition}
\begin{proof}
Of the letters that occur in $d_1\cdots d_i$, let $y$ be the one whose last occurrence comes earliest, and let $d_j$ be this last occurrence. At least two other letters occur after it, so $j\le i-2$. Let $z=d_{j+1}$; then $z\ne y$. Let
\[
 \rho=T_{d_{j+1}}\cdots T_{d_i}(\eps).
\]
The letters of $\rho$ are among $d_{j+1},\dots,d_i$, so $y$ does not occur in $\rho$. The word $\rho$ starts with $z$, and it has at least two letters, so $\rho=zr$ with a nonempty word $r$ that does not contain $y$. Put
\[
 \sigma=T_y(\rho)=y\,z\,T_y(r),\qquad v=z\,T_y(r)\,y .
\]
Then $\pi_i=S_{j-1}(\sigma)$. By Lemma~\ref{lem:shift}, $v$ is $z$-bad, so $S_{j-1}(v)$ is $z$-bad by Lemma~\ref{lem:step}. In particular,
\[
 u=S_{j-1}(v)\,z
\]
is not a palindrome pair. The words $v$ and $\sigma$ contain every letter the same number of times, so $S_{j-1}(v)$ and $S_{j-1}(\sigma)=\pi_i$ have the same length, and $|u|=|\pi_i|+1$.

It remains to show that $u$ is a factor of $c$. Since $y$ does not occur among $d_{j+1},\dots,d_i$, we have $T_{d_{j+1}}\cdots T_{d_i}(y)=\rho\,y\,\rho$; this follows by induction from $T_a(pyq)=T_a(p)\,y\,T_a(q)$ for $a\ne y$. Moreover, $T_y(\rho y\rho)=T_y(\rho)\,T_y(\rho)=\sigma\sigma$. So $S_i(y)=S_{j-1}(\sigma\sigma)$, and this is a factor of $c$ by Lemma~\ref{lem:facts}(b). Since $\sigma\sigma=y\,z\,T_y(r)\,y\,z\,T_y(r)=y\,vz\,T_y(r)$, the word $vz$ is a factor of $\sigma\sigma$. For every word $s$, the word $T_a(s)z$ is a prefix of $T_a(sz)$, so $S_{j-1}(v)z$ is a factor of $S_{j-1}(vz)$, and hence of $S_{j-1}(\sigma\sigma)$.
\end{proof}

\section{Proofs of the theorems}
\begin{proposition}\label{prop:all}
Let $n\ge1$. Then $c$ has a factor of length $n$ that is not a palindrome pair, except possibly if $n=|\pi_i|+1$ for some $i$ such that $d_1,\dots,d_i$ contain at most two different letters.
\end{proposition}
\begin{proof}
Let $w$ be the prefix of $c$ of length $n-1$. It is a prefix of $\pi_{n-1}$ by Lemma~\ref{lem:facts}(a). If $w=\pi_i$ for some $i$, then we use Proposition~\ref{prop:shift}. Otherwise, let $a,b$ be as in Proposition~\ref{prop:prefix}, and let $x\notin\{a,b\}$ be a letter of $d$. Then $wx$ is not a palindrome pair, and so its conjugate $xw$ is not a palindrome pair. The word $xw$ is a prefix of $x\pi_{n-1}$, so it is a factor of $c$ by Lemma~\ref{lem:facts}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Only finitely many $i$ have the property that $d_1,\dots,d_i$ contain at most two different letters. So Proposition~\ref{prop:all} gives the first statement. The second statement follows, since every Arnoux--Rauzy word has the same factors as a standard one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bon}]
Let $\mu$ be the $k$-bonacci morphism, and let $\tau$ be the morphism that maps every letter $i$ to $i+1$ modulo $k$. Then $\mu=\psi_0\tau$ and $\tau\psi_a=\psi_{a+1}\tau$, so $\mu^n=\psi_0\psi_1\cdots\psi_{n-1}\tau^n$ and $\mu^n(0)=\psi_0\psi_1\cdots\psi_{n-1}(n)$, where the letters are taken modulo $k$. So the $k$-bonacci word is the standard episturmian word with the directive sequence $0,1,\dots,k-1,0,1,\dots$. The numbers $i$ in Proposition~\ref{prop:all} are $0,1,2$, and $|\pi_0|,|\pi_1|,|\pi_2|$ are $0,1,3$. So for $n\notin\{0,1,2,4\}$ there is a factor of length $n$ that is not a palindrome pair.

Every word of length at most $2$ is a palindrome pair. Let $u$ be a factor of length $4$. Of two adjacent letters in $u$, at least one is $0$. If $u$ has the form $0b0b'$ or $b0b'0$ with any letters $b,b'$, then it is a palindrome pair. Otherwise $u=b00b'$ with $b,b'\ne0$. The $k$-bonacci word is a limit of words of the form $T_0(w)$ with $w=T_1(v)$. In $T_0(w)$, a letter $0$ that is followed by another $0$ is the image of a letter $0$ of $w$, and each letter different from $0$ comes from the same letter of $w$. So $b0b'$ is a factor of $w=T_1(v)$. Of two adjacent letters in $T_1(v)$ at least one is $1$, so $b=b'=1$, and $u=1001$ is a palindrome.
\end{proof}

\noindent\textbf{Remark.} The number of letters is used in the choice of $x$ in the proof of Proposition~\ref{prop:all}, and in Proposition~\ref{prop:shift}. For two letters, Proposition~\ref{prop:prefix} still holds, but there may be no letter $x$ that is different from $a$ and $b$. This agrees with the result of~\cite{br} that all Sturmian words have property PP.

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorem~\ref{thm:main} for standard episturmian words and Theorem~\ref{thm:bon} are formalized in Lean~4. The files are in the commit \texttt{f5a085a82a763e}\allowbreak\texttt{2e572f48963a7c}\allowbreak\texttt{b8fa2833fb2f} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
theorem PalPair.finite_PP {d w : Nat -> A} (hw : Directed d w)
    (hd : Recur d) {i j k : Nat}
    (hij : d i != d j) (hik : d i != d k) (hjk : d j != d k) :
    {n | forall u, Fac w u -> u.length = n -> PP u}.Finite

theorem PalPair.bon_iff (m n : Nat) :
    (forall u, Fac (bon m) u -> u.length = n -> PP u) <->
      n = 0 \/ n = 1 \/ n = 2 \/ n = 4
\end{verbatim}
}
\begin{sloppypar}
Here \texttt{PP u} says that \texttt{u} is a palindrome pair, \texttt{Fac w u} says that \texttt{u} is a factor of the infinite word \texttt{w}, \texttt{Directed d w} says that all words $\psi_{d_1}\cdots\psi_{d_n}(d_{n+1})$ are prefixes of \texttt{w}, and \texttt{Recur d} says that every letter of \texttt{d} occurs infinitely often. In Lean the sequence \texttt{d} starts with index $0$. The theorem \texttt{exists\_directed} shows that every sequence \texttt{d} has such a word \texttt{w}. The word \texttt{bon m} is the $k$-bonacci word for $k=m+3$, and it is defined by the iterates of the morphism \texttt{bonMor m} on the letter $0$. The statement that every Arnoux--Rauzy word has the same factors as a standard one is cited and not formalized. A word \texttt{s} is $x$-bad if \texttt{Good x s} holds. Lemma~\ref{lem:step} is \texttt{Good.T}, Proposition~\ref{prop:prefix} is \texttt{prefix\_cases}, Proposition~\ref{prop:shift} is \texttt{shift\_word}, and Proposition~\ref{prop:all} is \texttt{exists\_factor}.
\end{sloppypar}

The proof is in the files \path{Proofs/PpCore.lean}, \path{Proofs/PpWord.lean}, and \path{Proofs/PpMain.lean}. The file \path{Proofs/Check/PalPair.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We also checked Theorem~\ref{thm:bon} by computer for $k=3,4,5$ and $n<200$. We searched for earlier proofs on 26 December 2026 (papers that cite~\cite{br}, arXiv, Zenodo, GitHub, and the web) and found only the two sources for the Tribonacci word that are mentioned in the introduction.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}